\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usetikzlibrary{calc,fit,backgrounds,arrows.meta}
\usepackage[hidelinks,pdfauthor={D\'aniel Varga},
  pdftitle={Gently sloping bands avoiding unit equilateral triangles have density at most one half}]{hyperref}

\definecolor{bandfill}{RGB}{190,222,250}
\definecolor{bandedge}{RGB}{25,95,170}
\definecolor{compfill}{RGB}{244,238,249}
\definecolor{chordcol}{RGB}{20,120,35}
\definecolor{uppercol}{RGB}{232,112,10}
\definecolor{lowercol}{RGB}{208,20,125}
\definecolor{greenedge}{RGB}{60,150,105}
\definecolor{greenfill}{RGB}{237,247,240}
\definecolor{greeninner}{RGB}{207,233,214}
\definecolor{purpedge}{RGB}{120,55,150}
\definecolor{purpfill}{RGB}{249,245,252}
\definecolor{purpinner}{RGB}{229,216,241}
\definecolor{callfill}{RGB}{253,246,230}
\definecolor{calledge}{RGB}{125,105,75}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb{R}}
\DeclareMathOperator{\tr}{tr}

\title{Gently sloping bands avoiding unit equilateral triangles\protect\\
have density at most one half}
\author{D\'aniel Varga\thanks{Supported by grant NKFIH-153165 and by the Ministry of
Innovation and Technology \mbox{NRDI Office} within the framework of the
Artificial Intelligence National Laboratory \mbox{(RRF-2.3.1-21-2022-00004)}.}\\[3pt]
{\small HUN-REN Alfr\'ed R\'enyi Institute of Mathematics, Budapest}}
\date{}

\begin{document}
\maketitle
\vspace{-6mm}

\begin{abstract}
Let a Borel planar set be a union of level curves of a $C^1$ function
whose gradient makes an angle uniformly less than $15^\circ$ with the
upward vertical. If the set avoids unit equilateral triangles, its
upper Banach density is at most $1/2$. Straight parallel stripes attain
the bound. The proof pairs points on each level curve by unit chords
and compares the areas swept out by their endpoints and their two
equilateral apices. As a consequence, a sufficiently small compactly
supported $C^1$ deformation of the straight stripes cannot gain area
while preserving triangle avoidance.
\end{abstract}

% Figure 1. The level curves are y = c + (0.10+0.015c) cos(2(x-0.66-0.10c)), shifted so
% that a = (0,0) lies on the curve c = 0; their slopes stay below tan(13.5 degrees) in
% the window. The band A is -0.40 <= c <= 0.40. T(a) is the point of the curve c = 0 at
% distance one from a, and the two apices are a + R_{+-}(T(a)-a), computed numerically.
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=3.4cm,y=3.4cm,
  declare function={lev(\x,\lv)=\lv+(0.10+0.015*\lv)*cos(deg(2*(\x-0.66-0.10*\lv)))-0.02482;},
  note/.style={rounded corners=5pt,align=center,font=\small\itshape,inner xsep=6pt,inner ysep=5pt}]
  % ---- left panel: one band of A and the complement on both sides
  \begin{scope}
    \clip[rounded corners=7pt] (-0.65,-1.13) rectangle (1.55,1.15);
    \fill[compfill] (-0.65,-1.13) rectangle (1.55,1.15);
    \fill[bandfill] plot[domain=-0.65:1.55,samples=40,smooth] (\x,{lev(\x,0.40)})
      -- plot[domain=1.55:-0.65,samples=40,smooth] (\x,{lev(\x,-0.40)}) -- cycle;
    \foreach \cc in {-0.40,0.40}
      \draw[bandedge,line width=1.1pt]
        plot[domain=-0.65:1.55,samples=40,smooth] (\x,{lev(\x,\cc)});
    \foreach \cc in {-0.68,0,0.68}
      \draw[bandedge!75!gray,dashed,line width=0.4pt]
        plot[domain=-0.65:1.55,samples=40,smooth] (\x,{lev(\x,\cc)});
  \end{scope}
  \coordinate (a)  at (0,0);
  \coordinate (T)  at (0.9986,0.0531);
  \coordinate (Cp) at (0.4533,0.8914);
  \coordinate (Cm) at (0.5453,-0.8382);
  \node[chordcol,align=center,font=\footnotesize,inner sep=0pt] at (0.500,0.204)
    {$v(a)=T(a)-a$\\[2pt] $|v(a)|=1$};
  \draw[uppercol,line width=1.1pt,line join=round] (a) -- (Cp) -- (T);
  \draw[lowercol,line width=1.1pt,line join=round] (a) -- (Cm) -- (T);
  \draw[chordcol,line width=1.5pt,shorten >=2.2pt,-{Stealth[length=8pt,width=6.5pt]}] (a) -- (T);
  \fill (a) circle[radius=2.5pt];
  \fill (T) circle[radius=2.5pt];
  \filldraw[fill=uppercol,draw=uppercol!55!black,line width=0.5pt] (Cp) circle[radius=2.8pt];
  \filldraw[fill=lowercol,draw=lowercol!55!black,line width=0.5pt] (Cm) circle[radius=2.8pt];
  \node[below left=1pt]  at (a)  {$a$};
  \node[below right=1pt] at (T)  {$T(a)$};
  \node[uppercol!90!black,above=4pt,font=\large] at (Cp) {$C_+(a)$};
  \node[lowercol!90!black,below=4pt,font=\large] at (Cm) {$C_-(a)$};
  \node[bandedge,font=\LARGE] at (-0.45,0.115) {$\boldsymbol{A}$};
  \node[font=\Large] at (-0.40,0.78)  {$A^c$};
  \node[font=\Large] at (-0.40,-0.92) {$A^c$};
  % ---- callout
  \node[note,fill=callfill,draw=calledge,line width=0.6pt] (call) at (1.15,1.14)
    {third vertices must\\ lie outside $A$};
  \draw[calledge!70!black,line width=0.6pt,-{Stealth[length=6pt]}]
    (call.south west) ++(0.10,0) to[out=-115,in=0] ($(Cp)+(0.075,0)$);
  \draw[calledge!70!black,line width=0.6pt,-{Stealth[length=6pt]}]
    (call.south) ++(0.22,0) .. controls (1.52,0.30) and (1.42,-0.84) .. ($(Cm)+(0.075,0)$);
  % ---- right column
  \coordinate (R) at ($(1.55,0)+(3.9cm,0.13cm)$);
  \node (f1) at ($(R)+(0,2.96cm)$) {$C_\pm(a)=a+R_\pm v(a)$};
  \node (f2) at ($(R)+(0,2.20cm)$) {$\det DC_+ + \det DC_- = 1+\det DT$};
  \node[note,fill=greeninner,text width=5.6cm] (f3) at ($(R)+(0,1.08cm)$)
    {The two apex maps together\\ distort area exactly as much\\ as the identity and $T$.};
  \node (g1) at ($(R)+(0,-1.20cm)$) {$|C_+(S)|+|C_-(S)|=|S|+|T(S)|$};
  \node[note,fill=purpinner,text width=5.6cm] (g2) at ($(R)+(0,-2.08cm)$)
    {complement area $\ge$ occupied area,\\ up to $O(L)$ in a square of side $L$};
  \node[note,fill=purpinner,text width=5.6cm,font=\large\bfseries,text=purpedge!70!black,
    inner ysep=4pt] (g3) at ($(R)+(0,-3.27cm)$) {density$\boldsymbol{(A)\le\dfrac12}$};
  \begin{scope}[on background layer]
    \node[fit=(f1)(f2)(f3),inner sep=7pt,rounded corners=8pt,draw=greenedge,fill=greenfill,
      line width=0.9pt] (box1) {};
    \node[fit={(g1)(g2)(g3)($(g1.north)+(0,7pt)$)},inner sep=7pt,rounded corners=8pt,
      draw=purpedge,fill=purpfill,line width=0.9pt] (box2) {};
  \end{scope}
  \node[fill=purpedge,text=white,font=\bfseries\itshape,rounded corners=7pt,inner xsep=14pt,
    inner ysep=3.5pt] at (box2.north) {Consequence};
\end{tikzpicture}
\caption{The proof of Theorem~\ref{thm:bands} in one picture. The dashed curves are level
curves of $F$, and $R_\pm$ is the rotation through $\pm\pi/3$. Key idea: although the bands are
curved, the apex maps $C_\pm$ together distort area exactly as much as the identity and $T$.
Since $T$ maps $A$ onto itself and $C_\pm$ map $A$ into $A^c$, the complement fills at least as
much of a large square as $A$ does, up to a boundary term.}
\label{fig:idea}
\end{figure}

\section{The density bound}

A set $A\subseteq\R^2$ \emph{avoids unit equilateral triangles} if it
contains no three points at pairwise distance one. For measurable $A$,
write $|A|$ for its Lebesgue measure and define its upper Banach density by
\[
  d^*(A)=\limsup_{L\to\infty}\ \sup_{z\in\R^2}
     \frac{|A\cap(z+[0,L]^2)|}{L^2}.
\]
Czifra, D\'ucz, Madarasi, Varga and Zs\'amboki proved the upper bound
$9/16$ for triangle-avoiding sets and conjectured that the sharp bound
is $1/2$ \cite{czifra}. Straight stripes and the zebra-like colorings of
Jel\'inek, Kyn\v{c}l, Stola\v{r} and Valla give examples of density
$1/2$ in which both color classes avoid unit equilateral triangles
\cite{jelinek}. The following result imposes a geometric hypothesis on
$A$ and allows its complement to contain unit equilateral triangles.

\begin{theorem}\label{thm:bands}
Let $F\colon\R^2\to\R$ be $C^1$. Suppose that $F_y>0$ and that, for
some constant $0\le k<\tan(\pi/12)$,
\[
  |F_x|\le kF_y \qquad\text{on }\R^2.
\]
If $E\subseteq\R$ is Borel and $A=F^{-1}(E)$ avoids unit equilateral
triangles, then $d^*(A)\le 1/2$.
\end{theorem}

Along a level curve the slope is $-F_x/F_y$. Taking $E$ to be a union
of intervals gives bands whose widths may vary from point to point.
Neither $F$ nor $A$ needs to be periodic.
Figure~\ref{fig:idea} shows the three maps used in the proof.

\begin{proof}
Choose $\alpha$ with $\arctan k<\alpha<\pi/12$. Write
$u_\theta=(\cos\theta,\sin\theta)$ and
$u'_\theta=(-\sin\theta,\cos\theta)$ for its derivative in $\theta$, and
let $R_+$ and $R_-$ denote
rotation through $\pi/3$ and $-\pi/3$, respectively. We use
$R_++R_-=I$.

For each $a\in\R^2$, choose the rightward unit chord from $a$ to its
own level curve. More precisely, solve
\begin{equation}\label{eq:chord}
  F(a+u_\theta)-F(a)=0, \qquad -\alpha\le\theta\le\alpha .
\end{equation}
The directional derivative of $F$ along $u_{-\alpha}$ is strictly
negative everywhere, and along $u_{\alpha}$ it is strictly positive.
Integration along a unit segment gives the same signs for the
difference in \eqref{eq:chord} at the two endpoints of the angle
interval. Moreover, $\nabla F$ and $u'_\theta$ each make an angle at
most $\alpha$ with the upward vertical. Thus
$\nabla F(a+u_\theta)\cdot u'_\theta>0$ throughout the interval.
There is a unique solution $\theta(a)$, and the implicit function
theorem makes it $C^1$ in $a$.

Set $v(a)=u_{\theta(a)}$ and define the other endpoint and the two
equilateral apices by
\[
  T(a)=a+v(a),\qquad C_+(a)=a+R_+v(a),\qquad C_-(a)=a+R_-v(a).
\]
We first show that each map is a diffeomorphism. Given the right
endpoint $b$, recover its chord by solving
$F(b)-F(b-u_\theta)=0$. The same endpoint signs hold, and the
derivative is $\nabla F(b-u_\theta)\cdot u'_\theta>0$.
This gives a unique $C^1$ inverse for $T$.

Next fix a candidate apex $z=C_+(a)$. For a given angle the two
endpoints must be
\[
  a_\theta=z-R_+u_\theta,\qquad b_\theta=z+R_-u_\theta.
\]
Since $b_\theta-a_\theta=u_\theta$, the difference
$F(b_\theta)-F(a_\theta)$ again has opposite signs at $-\alpha$ and
$\alpha$. Its derivative is
\[
  \nabla F(b_\theta)\cdot R_-u'_\theta
  +\nabla F(a_\theta)\cdot R_+u'_\theta.
\]
Each dot product is positive, because the angle between its two
vectors is at most $\pi/3+2\alpha<\pi/2$. This gives a unique $C^1$
inverse for $C_+$. Interchanging $R_+$ and $R_-$ gives the inverse
for $C_-$. All three maps preserve orientation. Indeed, replacing $F$
by $F_t(x,y)=(1-t)y+tF(x,y)$ for $0\le t\le1$ preserves the slope
bound. The same constructions give diffeomorphisms whose derivatives
depend continuously on $t$, starting with translations at $t=0$.

It remains to count area. Since $v$ has unit length, $Dv$ has rank at
most one. Using $\det(I+B)=1+\tr B+\det B$ for a $2\times2$ matrix
$B$, we obtain the pointwise identity
\begin{equation}\label{eq:area}
\begin{aligned}
  \det DC_+ + \det DC_-
    &= 2+\tr\big((R_++R_-)Dv\big) \\
    &= 2+\tr Dv = 1+\det DT.
\end{aligned}
\end{equation}
For any bounded Borel set $S\subseteq A$, integration and change of
variables therefore give
\begin{equation}\label{eq:balance}
  |C_+(S)|+|C_-(S)|=|S|+|T(S)|.
\end{equation}
Since $F(T(a))=F(a)$ and $T$ is bijective, $T(A)=A$. For each
$a\in A$, the points $a,T(a)$ belong to $A$ and are a unit distance
apart, so both $C_+(a)$ and $C_-(a)$ belong to $A^c$.

Take $S=A\cap Q$, where $Q$ is a square of side $L>2$. Let $Q^-$ and
$Q^+$ be the concentric squares of sides $L-2$ and $L+2$.
Every map moves points a distance one, so $T(S)$ contains $A\cap Q^-$
and each $C_\pm(S)$ lies in $Q^+\setminus A$. Hence \eqref{eq:balance}
gives
\[
  |A\cap Q|+|A\cap Q^-|\le 2|Q^+\setminus A|.
\]
Both boundary strips have area $O(L)$ uniformly in the position of
$Q$. It follows that $2|A\cap Q|\le 2|Q\setminus A|+O(L)$.
Dividing by $L^2$ and passing to the upper Banach density proves the
theorem.
\end{proof}

\section{Straight stripes and compact modifications}

Put $h=\sqrt{3}/2$ and let
\[
  E_0=\bigcup_{j\in\mathbb Z}[2jh,(2j+1)h),\qquad
  A_0=\R\times E_0 .
\]
This set has density $1/2$ and avoids unit equilateral triangles.
Indeed, the two successive gaps between the ordered vertex heights of
such a triangle are, up to interchange, $\sin t$ and
$\sin(\pi/3-t)$ for some $0\le t\le\pi/6$, as seen by taking the edge
closest to horizontal. Each gap is at most $h$, and their sum is
$\sin(\pi/3+t)\ge h$. Thus all three heights cannot lie in one
half-open stripe of width $h$. Occupying two distinct stripes of
$A_0$ would require a successive gap strictly greater than $h$.
Taking $F(x,y)=y$ shows that Theorem~\ref{thm:bands} is sharp.

A \emph{compact modification} $B$ of $A_0$ agrees with $A_0$ outside
some compact set. Its net area gain is the finite quantity
\[
  G(B)=|B\setminus A_0|-|A_0\setminus B|.
\]

\begin{proposition}\label{prop:compact}
There exists a measurable triangle-avoiding set of upper Banach density
greater than $1/2$ if and only if there exists a measurable
triangle-avoiding compact modification $B$ of $A_0$ with $G(B)>0$.
\end{proposition}

\begin{proof}
Suppose first that $d^*(A)>1/2$ and $A$ avoids unit equilateral
triangles. For some $\delta>0$ there are arbitrarily large squares $Q$
of side $L$ with $|A\cap Q|\ge(1/2+\delta)L^2$. Let $Q'$ be the
concentric square of side $L+4$. Use $A\cap Q$ inside $Q$, leave
$Q'\setminus Q$ empty, and keep $A_0$ outside $Q'$. Points in $Q$ and
outside $Q'$ are more than a unit distance apart, so the resulting
set $B$ avoids the triangle. By vertical periodicity,
$|A_0\cap Q'|=\tfrac12|Q'|+O(L)$ uniformly in the position of $Q'$.
Consequently $G(B)=|A\cap Q|-|A_0\cap Q'|\ge\delta L^2-O(L)>0$
for sufficiently large $L$.

Conversely, suppose $G(B)>0$ and choose a rectangle $P$ containing
the compact region of modification at distance greater than one from
its boundary. Take the height of $P$ to be a multiple of $2h$, so the
lattice of translates tiling the plane by $P$ preserves $A_0$. Repeat
the modification in every cell. A unit triangle meets at most one
modified region. If it meets one, membership of its three vertices is
determined by the corresponding translate of $B$. Otherwise it is
determined by $A_0$. Thus the periodic set avoids the triangle
and has density $1/2+G(B)/|P|$.
\end{proof}

\begin{corollary}
Let $F$ satisfy the hypotheses of Theorem~\ref{thm:bands} and agree
with $(x,y)\mapsto y$ outside a compact set. If $B=F^{-1}(E_0)$
avoids unit equilateral triangles, then $G(B)\le0$. In particular,
the same conclusion holds for $B=\Phi(A_0)$ whenever $\Phi$ is a
diffeomorphism sufficiently $C^1$-close to the identity, equals the
identity outside a compact set, and $B$ avoids the triangle.
\end{corollary}

\begin{proof}
Choose $P$ as in Proposition~\ref{prop:compact}, enclosing the support
of $F(x,y)-y$. Extend this difference periodically from $P$ to the
plane, and add $y$ back to obtain $\widetilde F$. On each cell the new
height function is a translate of $F$ plus a vertical period of
$E_0$. It is $C^1$ across cell boundaries because it equals $y$ in a
neighborhood of each boundary, and it satisfies the original slope
bound everywhere. Its preimage of $E_0$ is exactly the repeated
modification in the proof of Proposition~\ref{prop:compact}.
Theorem~\ref{thm:bands} bounds the density of this set by $1/2$,
giving $G(B)\le0$. For the last assertion take $F$ to be the second
coordinate of $\Phi^{-1}$. Its gradient is uniformly close to $(0,1)$
when $\Phi$ is sufficiently $C^1$-close to the identity.
\end{proof}

The unrestricted conjecture amounts to bounding $G(B)$ for every
triangle-avoiding compact modification. Such a modification may
terminate a band or introduce an isolated component. The construction
of a same-level unit chord through every point uses the foliation
hypothesis of Theorem~\ref{thm:bands}.

\medskip
{\small\noindent\textbf{Use of AI.}
In a discussion initiated by the author, OpenAI's ChatGPT proposed the
argument and drafted the text. Figure~\ref{fig:idea} was drawn by
Anthropic's Claude after an illustration by ChatGPT.\par}

\end{document}